\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{173C55}
\definecolor{accent}{HTML}{09695F}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  pdftitle={The Banach--Mazur radius of the cube},pdfauthor={Jim Broadbent},
  pdfsubject={A geometric proof of the sharp order and the Gaussian lower bound}]{hyperref}

\renewcommand{\sectionmark}[1]{}
\newcommand{\running}[1]{\markright{#1}}
\newcommand{\topic}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\step}[1]{\par\medskip\noindent{\color{ink}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\partline}[1]{\par\bigskip\noindent{\small\sffamily\bfseries\color{accent}#1}\par\nobreak}
\newtheorem*{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathrm F}
\newcommand{\dist}{d_{\mathrm{BM}}}
\newcommand{\rad}{R_\infty}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat C}
\newcommand{\wy}{\widehat Y}
\newcommand{\Dg}{D_{\mathrm g}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diver}{div}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\running{The theorem}
\noindent{\LARGE\bfseries\color{ink}The Banach--Mazur radius of the cube\par}
\vspace{7pt}
\noindent{\large Jim Broadbent}\hfill 29 December 2026\par
\vspace{6pt}\noindent{\color{ink}\rule{\linewidth}{0.6pt}}\par
\smallskip
\noindent\textbf{Abstract.}
The supremum of the Banach--Mazur distances from real $n$-dimensional
normed spaces to the cube has order $n^{2/3}(\log n)^{-1/6}$.
For the upper bound we share a correction among groups of columns
and repair the exceptional directions. For the lower bound we use
polars of symmetric Gaussian polytopes with $2n$ generators. A basis
of small distortion would yield a sparse description that fails a
Gaussian test. Integration by parts bounds the failure probability
for each fixed description, and a counting argument makes the bound uniform.

\step{Statement}
For real normed spaces of equal finite dimension put
\[
 \dist(X,Y)=\inf_{T:X\simeq Y}\|T\|\,\|T^{-1}\|,\qquad
 \rad(n)=\sup_{\dim X=n}\dist(X,\ell_\infty^n),
\]
where $T$ ranges over linear isomorphisms. Write
$s(n)=n^{2/3}/(\log n)^{1/6}$ for $n\ge2$, with natural logarithms.
\begin{mainthm}
There are absolute constants $c,C>0$ such that for every integer $n\ge2$,
\[
 \boxed{\qquad c\,s(n)\ \le\ \rad(n)\ \le\ C\,s(n).\qquad}
\]
Let $g_1,\ldots,g_{2n}$ be independent standard Gaussian vectors
in $\R^n$ and put $\Gamma=[g_1,\ldots,g_{2n}]$. On a measurable set
of probability at least $1-C\e^{-cn}$, the function
$p_\Gamma(x)=\max_j|\ip{x}{g_j}|$ is a norm with unit ball
$\big(\conv\{\pm g_1,\ldots,\pm g_{2n}\}\big)^\circ$, and
\[
 X_\Gamma=(\R^n,p_\Gamma)\qquad\text{satisfies}\qquad
 \dist(X_\Gamma,\ell_\infty^n)\ge c\,s(n).
\]
\end{mainthm}

\step{Earlier bounds}
Friedland, Naor and Youssef~\cite{FNY} obtained the upper bound
$O(n^{2/3})$ by determinant optimization. For the Gaussian model
above, Friedland~\cite{F} obtained a lower bound of order
$n^{2/3}(\log n)^{-5/6}$. We build on these methods to obtain the
same logarithmic exponent in both bounds.

\step{Why this scale}
The upper bound introduces a scale $R$ and a trace budget $k$ related by
$R^2=n^2/k$. Direct correction gives a squared-cost bound $k^2/R^2$.
The threshold in Part I reduces that leading term by a factor of
order $\log n$; we can therefore take
\[
 k=R\sqrt{\log n},\qquad R=n/\sqrt{k}=s(n).
\]
For a proposed lower-bound scale $t$, the small-record test needs
$kt^2$ small compared with $n^2$, while counting requires $t^2\log n$
small compared with $k^2$. Balancing gives the same scale. Part II
uses its own integer $k$ and explicit slack.

\step{A common geometric quantity}
For a rectangular frame $V$ of full row rank $n$, the matrix
$\Pi=V^*(VV^*)^{-1}V$ projects orthogonally onto its row space.
Since $\tr\Pi=n$, the total diagonal mass beyond the first $n$
columns equals the deficit $\sum_{i\le n}(1-\Pi_{ii})$.
In Part I we share the extra columns to repair this deficit. In Part II
the extra mass first controls the number of rounding samples and then
forces a large energy in the test when the record is long.

\clearpage
\running{Coordinates and polarity}
\section*{\color{ink}Coordinates and polarity}
Throughout, $n\ge2$. All matrices are real, $A^*$ denotes transpose
and $A^{-*}=(A^{-1})^*$. Unless otherwise specified, norms are
Euclidean or induced operator norms. Write $\ip{A}{B}_\F=\tr(AB^*)$
and $\|A\|_\F^2=\tr(AA^*)$. We use $\preceq$ for positive semidefinite
order. Write $e_i$ for coordinate unit vectors, $B_p^m$ for the unit
ball of $\ell_p^m$, and $K^\circ=\{x:\ip{x}{y}\le1\ \forall y\in K\}$.

\step{Feasible distortion}
Choose a basis map $E:\R^n\to X$ and put $p(x)=\|Ex\|_X$. These
are exactly the norms on $\R^n$: each defines a normed space, and
all are continuous in finite dimension. Say that $D$ is feasible if $D\ge1$ and an
invertible $A$ satisfies
\begin{equation*}\label{eq:fit}
 \|Ax\|_\infty\le p(x)\le D\|Ax\|_\infty\quad(x\in\R^n).
 \tag{F}
\end{equation*}
If $T:X\to\ell_\infty^n$ is invertible and $\|T\|\|T^{-1}\|\le D$,
then $D\ge1$ by composition. Take $A=TE/\|T\|$; then
$\|Ax\|_\infty\le p(x)\le\|T^{-1}\|\|T\|\|Ax\|_\infty$.
Conversely, $T=AE^{-1}$ has norm at most one and inverse norm at
most $D$. Thus the infimum of feasible $D$ is precisely the distance;
attainment is not required.

\step{The body used for columns}
Let $K=\{y:\ip{x}{y}\le p(x)\ \forall x\}$. It is closed, convex and
symmetric. Testing $\pm e_i$ gives boundedness. The positive minimum
of $p$ on the sup-norm sphere puts a positive multiple of every
$\pm e_i$ in $K$. For $x\ne0$, extend the functional $tx\mapsto tp(x)$
by Hahn--Banach. This gives $p(x)=\max_{y\in K}\ip{x}{y}$, also true
at zero. The unit ball of $p$ is therefore $K^\circ$.
For invertible $N$, the inequalities \eqref{eq:fit} with $A=N^*$
are equivalent to
\[
 NB_1^n\subseteq K\subseteq DNB_1^n .
\]
The first says exactly that every column of $N$ lies in $K$, by
symmetry and convexity. For the second, test at $x=N^{-*}v$ with
$\|v\|_\infty\le1$. Maximizing $v^*N^{-1}y$ over signs gives
$\|N^{-1}y\|_1\le D$ for $y\in K$. Conversely
$x^*y\le\|N^*x\|_\infty\|N^{-1}y\|_1$; maximize over $K$.

\step{A column cost certificate}
An $n$ by $n$ matrix $M$ has cost at most $\Lambda\ge0$ in $K$ if
$Me_i=a_i y_i$, $y_i\in K$, $a_i\ge0$ and $\sum_i a_i^2\le\Lambda^2$.
Here $a_i$ bounds the gauge $\inf\{a\ge0:Me_i\in aK\}$, not $p(Me_i)$.
Cost bounds are subadditive: add the coefficients columnwise using
convexity (use $0\in K$ for a zero sum), then apply the Euclidean
triangle inequality. If $M$ is invertible and
$\sup_{y\in K}\|M^{-1}y\|\le s$, each $a_i>0$. Normalizing the
columns gives $N=M\diag(a_i^{-1})$ and
$\|N^{-1}y\|_1\le\Lambda s$ by Cauchy--Schwarz. Thus $\Lambda s$ is
feasible: it is at least one by testing $Ne_i\in K$. A certificate
in $LK$ for invertible $L$ pulls back by replacing $M$ with $L^{-1}M$,
preserving both bounds.

\step{Two matrix conventions}
For compatible products we cyclically permute the factors under
the trace, also for rectangular matrices. We use inverse comparison
only for positive definite matrices. Explicitly, if
$0\prec A\preceq B$ and $H=A^{-1}-B^{-1}$, then
\[
 H=B^{-1}(B-A)B^{-1}+HAH\succeq0.
\]
This follows by expanding the right side, and does not require $A$
and $B$ to commute. Likewise, if $U,V$ are positive semidefinite,
$\tr(UV)=\tr(U^{1/2}VU^{1/2})\ge0$. These facts will be used both
for the upper ellipsoid and for the regularized inverses in Part II.

\clearpage
\running{Exceptional directions}
\partline{PART I \quad SHARING A CORRECTION AMONG COLUMNS}
\topic{The price of exceptional directions}\label{sec:exception}
We first show how to repair an approximate basis when all errors
lie in one fixed subspace. Only its dimension matters, not the size of the errors.

\begin{lemma}\label{lem:exception}
Suppose $M$ has cost at most $\Lambda$ in $K$, $s>0$, and $H$ is a
subspace of dimension $b$ such that $K\subseteq M(sB_2^n)+H$.
Then $\sqrt2\,s\Lambda+2b$ is feasible for the support norm of $K$.
\end{lemma}

\step{Two determinant facts}
Write $\mathcal C_K=\conv\{yy^*:y\in K\}$. This set is compact:
by Carath\'eodory one needs at most $n^2+1$ points, so it is a
continuous image of a compact product with a simplex. Its elements are
positive semidefinite, and averaging the outer products of small
coordinate vectors gives a positive definite element. For $\tau>0$
maximize $\det(MM^*+\tau C)$ over $C\in\mathcal C_K$. The maximum is
positive. If $W$ is an invertible change with
$W(MM^*+\tau C)W^*=I$, the change of variables multiplies all
competing determinants by the same factor $\det(W)^2$. In particular
maximality is preserved even when $M$ also varies over a transported
family. Vary $C$ toward $yy^*$, $y\in K$. In the expansion of
$\det(I+tZ)$ by columns, the terms linear in $t$ replace exactly
one identity column by its column in $Z$. Their coefficients are the
diagonal entries of $Z$, with sum $\tr Z$. For
$Z=\tau W(yy^*-C)W^*$ the right derivative at zero is nonpositive,
so $\|Wy\|^2\le\tr(WCW^*)$. Averaging over a finite convex
representation of $C$ gives equality at every positive-weight
point, called a \emph{contact}. In particular
\[
 \max_{y\in K}\|Wy\|^2=\tr(WCW^*).
\]

We may further require $WM$ to be positive semidefinite. Start with
the inverse positive square root of $MM^*+\tau C$ and let $T$ be the
resulting transform of $M$. The columns of $T$ and of $(T^*T)^{1/2}$
have equal Gram matrices. Match them in order by orthogonal maps:
if the next pair $v,w$ differs, reflect in $(v-w)^\perp$. Their
lengths agree, so this sends $v$ to $w$; all previously matched
vectors are perpendicular to $v-w$. If they agree do nothing.
This orthogonal change on the left works even for singular $M$.

\begin{proof}[Proof of Lemma~\ref{lem:exception}]
If $b=0$, the range of $M$ contains $K$, which spans $\R^n$. Thus
$M$ is invertible with inverse radius at most $s$, and $s\Lambda$
is feasible. Otherwise take $\tau=b/s^2$, choose
$C,W$ as above, and set $S=WM$, $C'=WCW^*$. Then
$S^2+\tau C'=I$ and $\|S\|\le1$. Let $P$ project orthogonally onto
$WH$. We have $\tr(PC')\le b/\tau$ by $\tau C'\preceq I$. For each
$y=Mv+h$ with $\|v\|\le s$ and $h\in H$,
$\|(I-P)Wy\|=\|(I-P)Sv\|\le s$. Averaging over the representation
of $C$ bounds $\tr((I-P)C')$ by $s^2$. Hence
$\max_{y\in K}\|Wy\|^2=\tr C'\le2s^2$. Put $\rho=\sqrt2\,s$.

Set $Q=(I+S)^{-1}W$ and $N=M+\tau CQ^*$. The inverse here exists
since $S\succeq0$, and
\[
 WN=S+(I-S^2)(I+S)^{-1}=I.
\]
Thus $N$ is invertible and $\|N^{-1}y\|\le\rho$ on $K$.
For each contact $y$, the rank-one matrix $y(Qy)^*$ costs at most
$\|Qy\|\le\rho$: use symmetry for signs and $\|(I+S)^{-1}\|\le1$.
Averaging gives cost at most $\Lambda+\tau\rho$ for $N$.
The certificate yields $\rho\Lambda+\tau\rho^2=\sqrt2\,s\Lambda+2b$.
\end{proof}

\clearpage
\running{Optimal frame and widths}
\topic{An optimal frame and its ellipsoid}\label{sec:frame}
Set $L=\log n$, $k=n^{2/3}L^{1/3}$, $R=n/\sqrt k=s(n)$ and
$\theta=k^2/n^2$. Thus $\theta R^2=k$, $\theta k=L$ and
$k/R=\sqrt L$. Assume $L\ge1$.
Maximize $\det(SS^*+\theta C)$ jointly over
$Se_i=x_i/\sqrt n$, $x_i\in K$, and $C\in\mathcal C_K$.
Compactness and a positive definite competitor give a positive
maximum. Apply the change of variables of Section~\ref{sec:exception}
to all columns and to the body. From now on $K$ denotes that image,
$S\succeq0$ and, for a finite set $\mathcal I$ of contacts,
\begin{equation}\label{eq:frame}
 \begin{gathered}
 S^2+D=I,\qquad D=\theta C=BB^*,\\
 Be_j=\sqrt{\theta w_j}\,y_j,\quad y_j\in K,\quad
 w_j>0\ (j\in\mathcal I),\qquad \sum_j w_j=1 .
 \end{gathered}
\end{equation}
The frame $F=[S\ B]$ satisfies $FF^*=I$. Thus the last block of
$F^*F$ has trace $\tr D=\sum_i(1-\|s_i\|^2)$, where $s_i=Se_i$.
For $\rho=\max_{y\in K}\|y\|$, the variation gives $\tr D=\theta\rho^2$.
Replace just $s_i$ by $y/\sqrt n$ with $\|y\|=\rho$. The identity
$\det(I+UV)=\det(I+VU)$, applied to two columns, gives
\[
 1\ge\det(I-s_i s_i^*+yy^*/n)
 =(1-\|s_i\|^2)(1+\rho^2/n)+\ip{s_i}{y}^2/n .
\]
Hence $(1-\|s_i\|^2)\rho^2\le n\|s_i\|^2$.
Summing gives $\theta\rho^4=\rho^2\tr D\le n\tr S^2\le n^2$.
Since $\theta R^4=n^2$, it follows that $\rho\le R$ and $\tr D\le k$.

Define the correction
\begin{equation}\label{eq:corr}
 J=B^*(I+S)^{-1},\qquad S+BJ=I,\qquad J^*J\preceq D .
\end{equation}
Indeed $BJ=(I-S^2)(I+S)^{-1}=I-S$. The Gram matrix $Q=J^*J$
satisfies $Q(I+S)=I-S=(I+S)Q$. Products of commuting positive
semidefinite matrices are positive semidefinite; hence
$Q\preceq I-S$ since $SQ\succeq0$. Now $S(I-S)\succeq0$ gives
$I-S\preceq I-S^2=D$. Thus $J$ is a contraction and
$\|J\|_\F^2\le\tr D$. By symmetry and convexity $Bz$ has gauge at most
$\sqrt\theta\sum_j\sqrt{w_j}|z_j|\le\sqrt\theta\|z\|$.
Each $s_i$ costs at most $1/\sqrt n$. If $\tr D\le k/L$, the identity
in \eqref{eq:corr} therefore costs at most $1+\sqrt{\theta\tr D}\le2$.
Its inverse radius is $\rho\le R$, giving feasibility of $2R$.
Otherwise $\rho^2>R^2/L$, so $n/\rho^2<nL/R^2=kL/n$ and
\begin{equation}\label{eq:beta}
 \|Je_i\|^2\le1-\|s_i\|^2\le kL/n=:\beta \qquad(1\le i\le n).
\end{equation}

Our approximation will have the form $MU^{-1}=I+BV$. Conjugating
by $G$ gives
\[
 G^{-1}MU^{-1}G=I+(G^{-1}B)(VG).
\]
We need $G^{-1}B$
contractive and $G^{-1}K$ bounded on scale $R$, but also a small
$\tr G^2$ to control the mean squared error of $VG$.

\begin{lemma}\label{lem:ell}
There is a positive definite $G$ such that
\begin{equation}\label{eq:ell}
 \|G\|\le\sqrt2,\quad f:=\tr G^2\le10kL^2,\quad
 \|G^{-1}B\|\le1,\quad \sup_{y\in K}\|G^{-1}y\|\le4R.
\end{equation}
\end{lemma}

\clearpage
\running{Volumes and greedy coordinates}
\begin{proof}
We first bound squared volumes of parallelotopes: if $Y$ has $m$
columns in $K$ with $1\le m\le n$, then
\begin{equation}\label{eq:width}
 \det(Y^*Y)\le n^m\binom nm\le(\e n^2/m)^m .
\end{equation}
For a square $A$ let $\sigma_m(A)$ be the sum of its principal
minors of size $m$. Expansion of $\det(I+zA)$ identifies this sum
as the coefficient of $z^m$. Thus
$\sigma_m(UV)=\sigma_m(VU)$, also for rectangular factors.
For square $T$ the characteristic polynomials of $T^*T$ and $TT^*$
agree, so the same is true after subtracting them from the identity.
Also $\sigma_m$ is increasing on the positive semidefinite cone.
Indeed each compression preserves order. If $0\preceq A\preceq A+HH^*$,
the determinant comparison is immediate for singular $A$, and otherwise
the ratio is $\det(I+H^*A^{-1}H)\ge1$: the empty principal minor
contributes one and all other principal minors of $H^*A^{-1}H$
are nonnegative.

Put $Z=Y/\sqrt n$ and choose $W$ with $W(I+ZZ^*)W^*=I$.
Let $T=WS$ and $U=WZ$. By \eqref{eq:frame},
$I-TT^*=UU^*+WDW^*\succeq UU^*$. Consequently
\[
 \det(U^*U)=\sigma_m(UU^*)\le\sigma_m(I-TT^*)=\sigma_m(I-T^*T).
\]
Now $W^*W=(I+ZZ^*)^{-1}$, so
$U^*U(I+Z^*Z)=Z^*Z$. Since
$\det(W)^2\det(I+Z^*Z)=1$, the left side of the comparison is
$\det(W)^2\det(Z^*Z)$, with no assumption on the rank of $Z$.
For a set $A$ of $m$ indices, write $S_A$ for its selected columns.
The corresponding summand on the right is
\[
 \det(I-(WS_A)^*WS_A)
 =\det(W)^2\det(I+ZZ^*-S_AS_A^*).
\]
Cancel the common positive factor. Each determinant on the right is
at most one: replace the columns indexed by $A$ with $Z$, retaining
the same contact matrix. There are $\binom nm$ sets $A$, and
$\det(Z^*Z)=n^{-m}\det(Y^*Y)$. This gives the first
bound in \eqref{eq:width}. For the second, use
$\binom nm\le n^m/m!$ and $m^m/m!\le\e^m$ from the exponential series.

\step{Greedy coordinates}
At step $i$ maximize the Euclidean length of the tail in coordinates
$i,\ldots,n$ over $K$, and rotate that tail onto the $i$th axis.
Compactness gives a maximizer, and if the maximum is zero we use the
identity. Later rotations preserve earlier choices. Let $u_j$ be the
resulting orthonormal axes and $d_i$ the successive maximal lengths.
They are nonincreasing, since deleting a coordinate can only shorten
each tail. The first $i$ chosen columns are triangular
in the first $i$ coordinates and vanish below them. Their Gram
determinant is $\prod_{j\le i}d_j^2\ge d_i^{2i}$.
By \eqref{eq:width}, $d_i^2\le\e n^2/i$. In particular, with weights
starting at one and $\sum_{i=1}^n 1/i\le1+L$,
\[
 \sum_{j=1}^n j|\ip{y}{u_j}|^2
 =\sum_{i=1}^n\sum_{j\ge i}|\ip{y}{u_j}|^2
 \le \e n^2(1+L)\le10n^2L\qquad(y\in K).
\]
Take $H_0=\sum_j\min(1,kL/j)u_ju_j^*$ and $G=(D+H_0)^{1/2}$.
We have $0\prec H_0\preceq I$ and $D\preceq I$.
Thus $G^2\preceq2I$, $\tr G^2\le k+kL(1+L)\le10kL^2$, and
$G^{-1}BB^*G^{-1}\preceq I$. Since
$\min(1,kL/j)^{-1}\le1+j/(kL)$, inverse comparison with $H_0$ yields
\[
 \|G^{-1}y\|^2\le y^*H_0^{-1}y
 \le R^2+\frac{10n^2L}{kL}=11R^2.
\]
This proves \eqref{eq:ell}.
\end{proof}

\clearpage
\running{Sharing a correction}
\topic{How to share one column}\label{sec:share}
It remains to treat the case \eqref{eq:beta}. The direct bound on
the squared cost of $BJ$ in \eqref{eq:corr} is only $\theta k=L$.
Instead, we put one correction column at a reserved coordinate and
use a shear to distribute its effect over a whole group.

\step{Reserving coordinates}
Let $h=\ceil{n^{1/20}}$ and $q=\ceil{n/(h+1)}$. Then
$1\le h\le n$, $1\le q\le n$, $n\le q(h+1)$ and
$qh\le n+h\le2n$. For large $n$,
\[
 \beta h^6\le1,\qquad h^2\le k,\qquad f h^3\le q .
\]
Indeed $h\le2n^{1/20}$, so $\beta h^6\le64 n^{-1/30}L^{4/3}$
tends to zero. Then $h^6\le kLh^6\le n\le k^3$. Also
$fh^5\le10L(kLh^6)\le20Lqh$, so $fh^3/q\le20L/h\to0$.
Use the original column coordinates, not the greedy axes.
Reserve $q$ distinct indices $i_g$, including every $i$ with
$\|Ge_i\|^2>h^{-3}$; there are at most $fh^3$ such indices.
Write $Ee_g=e_{i_g}$, so $E^*E=I_q$.

\step{A balanced partition}
Split the remaining indices into $q$ groups $I_g$ of size at most
$h$. Write $\iota_g:\R^{I_g}\to\R^n$ for coordinate inclusion,
$P_{I_g}=\iota_g\iota_g^*$, $J_g=J\iota_g$ and $G_g=G\iota_g$.
We claim the groups and nonnegative $d_g$ can be chosen so that
\begin{equation}\label{eq:partition}
 \|J_g\|^2\le d_g,\qquad \sum_g d_g\le q\beta+\sqrt k .
\end{equation}
To see this, permute the $N=n-q\le qh$ remaining indices uniformly
and assign the positions cyclically to $q$ labels. Each position has
at most $\floor{(N-1)/q}$ partners with the same label. By symmetry
a pair of distinct indices collides with probability at most $1/q$;
for $N<2$ there are no pairs. Let $O_g$ be the off-diagonal part of
$J_g^*J_g$. Summing over ordered pairs gives
\[
 \E\sum_g\|O_g\|_\F^2\le q^{-1}\|J^*J\|_\F^2
 \le q^{-1}\|J\|_\F^2\le k/q.
\]
Fix a partition no worse than this mean. The diagonal entries are
bounded by $\beta$; put $d_g=\beta+\|O_g\|_\F$ and apply
Cauchy--Schwarz over $g$. This proves \eqref{eq:partition} and also
handles empty groups.

\step{The algebra of the shear}
Let $p_g$ be standard Gaussian in $\R^{I_g}$ and put
$(\iota_gp_g)^*$ in row $g$ of $P$. Only the individual group laws
are needed. Since $PE=0$, the shear $U=I-EP$ has inverse $I+EP$.
For $Z:\R^q\to\R^{\mathcal I}$ with columns $z_g$, set
\begin{equation}\label{eq:shear}
 M=SU+BZE^*,\qquad MU^{-1}=I+BV,\qquad V=Z(P+E^*)-J .
\end{equation}
Multiply on the right using $E^*E=I_q$ and \eqref{eq:corr}.
For $i\in I_g$, $Me_i=s_i-(p_g)_i s_{i_g}$, while
$Me_{i_g}=s_{i_g}+Bz_g$. Thus $MU^{-1}e_i=s_i+(p_g)_i Bz_g$.
Only the reserved column pays for $Bz_g$. We want
$\E[(p_g)_iz_g]=Je_i$, so every unreserved column is corrected in mean.

\step{The threshold}
Write $v_+=\max(v,0)$. For a scalar standard Gaussian $\gamma$ put
\[
 a=\sqrt L/100,\qquad
 \phi(v)=\sgn(v)\min\{1,(|v|-a)_+\},\qquad
 m=\E[\gamma\phi(\gamma)] .
\]
The function is odd, $|\phi|$ is $1$-Lipschitz, and
$a|\phi(v)|\le v\phi(v)$. On $|\gamma|\ge a+1$ the product is
$|\gamma|$. Integration of $v\e^{-v^2/2}$ on the positive tail gives
\[
 \E|\phi(\gamma)|\le m/a,\qquad
 m\ge\sqrt{2/\pi}\,\e^{-(a+1)^2/2}>0,\qquad m^{-2}\le h^{1/4}
\]
where the last bound is eventual. Indeed $(a+1)^2\le2a^2+2\le L/200$
for $L\ge1000$, and $\pi/2\le\e^{L/200}$. Thus
$m^{-2}\le\e^{L/100}\le\e^{L/80}\le h^{1/4}$.

\clearpage
\running{Threshold and correlation}
For the $j$th row $x^*$ of $J_g$, use the same draw as in $P$:
\begin{equation}\label{eq:response}
 (z_g)_j=
 \begin{cases}
 \displaystyle\frac{\|x\|}{m}\,
       \phi\!\left(\frac{\ip{x}{p_g}}{\|x\|}\right),&x\ne0,\\[4pt]
 0,&x=0 .
 \end{cases}
\end{equation}
In the local coordinates this gives
\begin{equation}\label{eq:correlation}
 \E z_g=0,\qquad \E[z_gp_g^*]=J_g,
 \qquad \E|(z_g)_j|\le\|x\|/a .
\end{equation}
For $x\ne0$ put $u=x/\|x\|$. Then $X=\ip{u}{p_g}$ is standard normal.
Each coordinate of $p_g-uX$ is a Gaussian form orthogonal to $X$, hence independent
of it: the joint characteristic function factors by the Pythagorean
identity for the coefficient vectors. Thus the residual contributes
zero, and the component along $u$ contributes $m\,u$ before rescaling.
Oddness gives centering. The absolute mean follows from the scalar
bound. Zero rows and empty groups need no division.

\running{Correlation and cost}
\topic{Cost, accuracy and inversion}\label{sec:upperfinish}
For each group, record the column energies and the correction cost:
\[
 b_g=Ge_{i_g},\quad t_g=\|G_g\|_\F^2,\quad
 l_g=\|J_g\|_\F^2,\quad c_g=\sum_j\sqrt{w_j}\,|(z_g)_j|.
\]
There are at most $h$ columns per group, each with squared length at
most $h^{-3}$ in $G$ and $\beta$ in $J$. Hence $t_g\le h^{-2}$ and
$l_g\le h\beta$. Disjointness gives $\sum_g l_g\le k$ and
$\sum_g(t_g+\|b_g\|^2)=f$.

\step{The cost and a covariance bound}
The three terms $S,-SEP,BZE^*$ give a cost certificate for $M$ of size
\[
 1+\sqrt{\|P\|_\F^2/n}+\sqrt{\theta\sum_g c_g^2}.
\]
Indeed the shear term in each unreserved column costs at most
$|(p_g)_i|/\sqrt n$, and correction $g$ costs at most $\sqrt\theta\,c_g$.
The mean of $\|P\|_\F^2/n$ is $\sum_g|I_g|/n\le1$.
By \eqref{eq:correlation} and Cauchy--Schwarz, $\E c_g\le\sqrt{l_g}/a$.

For two unit directions $u,v$ let $X=\ip{u}{p_g}$,
$Y=\ip{v}{p_g}$, $\rho=\ip{u}{v}$ and $H=|\phi|$. The residual
$Y-\rho X$ is independent of $X$, even at $|\rho|=1$. Subtract its
response inside the covariance. Since $0\le H\le1$,
\[
 \begin{aligned}
 |\Cov(H(X),H(Y))|
 &=\left|\E\big[(H(X)-\E H(X))(H(Y)-H(Y-\rho X))\big]\right|\\
 &\le|\rho|\,\E|X|\le|\rho|.
 \end{aligned}
\]
After the scaling in \eqref{eq:response} the absolute covariance for
rows $x_j,x_l$ is at most $m^{-2}|\ip{x_j}{x_l}|$, also if either
row vanishes. Expanding the variance and applying Cauchy--Schwarz
with $\sum_{j,l}w_jw_l=1$ gives
\[
 \Var(c_g)\le m^{-2}\|J_gJ_g^*\|_\F
 \le m^{-2}\sqrt{d_g l_g}.
\]
Add the squared means and apply Cauchy--Schwarz to
$\sum_g\sqrt{d_g l_g}$, using \eqref{eq:partition}:
\begin{equation}\label{eq:price}
 \theta\sum_g\E c_g^2
 \le\frac{\theta k}{a^2}
    +\theta m^{-2}\sqrt{k(q\beta+\sqrt k)}\le10001 .
\end{equation}
Indeed $qh\le2n$ and $h\le\sqrt k$ give
$h(q\beta+\sqrt k)\le3kL$. The square of the second term is at most
$3L^3/\sqrt h=o(1)$, using $m^{-2}\le h^{1/4}$. The first term is
$10000$ exactly.

\clearpage
\running{Controlling both errors}
\step{Two centered matrix increments}
The reserved columns leave a deterministic error $D_0=JEE^*G$. Set
\[
 X_g=z_g(G_gp_g+b_g)^*-J_gG_g^*,\qquad
 Y_g=(G_gp_g)(G_gp_g)^*-G_gG_g^* .
\]
Both increments are centered: in particular
$\E[z_g(G_gp_g)^*]=J_gG_g^*$ by \eqref{eq:correlation}.
Put $C_*=\sum_gG_gG_g^*$. Since $\sum_g P_{I_g}=I-EE^*$ and $G=G^*$,
\[
 VG=\sum_gX_g-D_0,\qquad GP^*PG-C_*=\sum_gY_g,\qquad
 0\preceq C_*\preceq G^2\preceq2I .
\]
Since $\|JE\|_\F^2\le q\beta$ we have $\|D_0\|_\F^2\le2q\beta$.
Centering only decreases a second moment. Crucially,
$\|z_g\|^2\le l_g/m^2$ pointwise, so the dependence of $z_g$ on
$p_g$ does not require any factorization of their joint moment.
As $\E\|G_gp_g+b_g\|^2=t_g+\|b_g\|^2$, we obtain
\begin{equation}\label{eq:error1}
 \|D_0\|_\F^2+\sum_g\E\|X_g\|_\F^2
 \le 2q\beta+\frac{h\beta f}{m^2}\le R .
\end{equation}
For the second increment put $C_g=G_gG_g^*$. For two linear forms
$A=u^*p_g$, $B'=v^*p_g$, Gaussian integration by parts
(as justified in Section~\ref{sec:test}) gives
$\E[A^2(B')^2]=\|u\|^2\|v\|^2+2\ip{u}{v}^2$:
differentiate $A(B')^2$ in direction $u$ and use the second moments.
Apply this to each pair of rows of $G_g$ and subtract the squared
mean of each entry. Thus
\begin{equation}\label{eq:error2}
 \sum_g\E\|Y_g\|_\F^2
 =\sum_g\big(t_g^2+\tr(C_g^2)\big)
 \le 2\sum_g t_g^2\le 2f/h^2\le R .
\end{equation}
Here $\tr(C_g^2)\le(\tr C_g)^2$ by positivity. For the eventual
inequalities in \eqref{eq:error1}--\eqref{eq:error2}, use
$q\beta\le2kL/h$, $\beta h^6\le1$, $m^{-2}\le h^{1/4}$ and
$f\le10kL^2$. Indeed $h\beta m^{-2}\le h^2\beta\le1/h$.
The two bounds are thus at most $14kL^2/h$ and $20kL^2/h$.
Dividing by $R=k/\sqrt L$ gives at most $14L^3/h$ and $20L^3/h$,
respectively, both tending to zero.

\step{One realization, not three}
For a centered random matrix $X$ and a fixed matrix $A$,
$\E\|A+X\|_\F^2=\|A\|_\F^2+\E\|X\|_\F^2$. Begin with accumulators
$-D_0,0$. For each group, with previous choices fixed, choose a
local draw for which the sum of the two new squared norms plus
\[
 R\big(\|p_g\|^2/n+\theta c_g^2\big)
\]
does not exceed its mean. Otherwise the excess would be strictly
positive everywhere and have integral zero. All terms are integrable
by boundedness of the response and Gaussian moments. Telescoping the
shift identities gives the initial squared bias plus the sums of
the local means as an upper bound. In units of $R$ the error terms
cost at most $1+1$ by \eqref{eq:error1}--\eqref{eq:error2}, and the
two penalties at most $1+10001$ by \eqref{eq:price}. Thus
\[
 A_1+A_2+R(T_1+T_2)\le10004R,
 \qquad
 \begin{array}{ll}
 A_1=\|VG\|_\F^2,&T_1=\|P\|_\F^2/n,\\
 A_2=\|GP^*PG-C_*\|_\F^2,&T_2=\theta\sum_g c_g^2 .
 \end{array}
\]
Each $T_i\le10004<101^2$, so $M$ costs at most
$1+\sqrt{T_1}+\sqrt{T_2}\le203$. Also $4A_1+A_2/4\le40016R$.

\clearpage
\running{Inversion outside a fixed subspace}
\step{Spectral deletion}
We spend dimension rather than cost on the directions in which the
two errors are large. The first cut makes the approximation invertible.
The second keeps the coefficients short when we undo the shear.

For $T=VG$ let $Q_1$ project onto eigenvectors of $T^*T$ with
eigenvalue at most $1/4$. Then $Z_0=TQ_1$ has norm at most $1/2$.
Each discarded direction contributes more than $1/4$ to
$\tr(T^*T)=A_1$, and hence
\[
 \rank(T-Z_0)=\rank(T(I-Q_1))\le\rank(I-Q_1)\le4A_1.
\]
Let $Q_2$ project onto the eigenspaces
of $GP^*PG$ with eigenvalue at most $4$. For every discarded unit
eigenvector $u$ the diagonal entry $u^*(GP^*PG-C_*)u$ exceeds $2$.
In this orthonormal basis the squared Frobenius norm dominates the
sum of the squared diagonal entries; no commutation with $C_*$
is assumed. Thus $\rank(I-Q_2)\le A_2/4$ and
$\|PGQ_2v\|\le2\|Q_2v\|$ for every $v$.

\step{A fixed exceptional space}
Since $\|G^{-1}BZ_0\|\le1/2$, we have
$\|(I+G^{-1}BZ_0)v\|\ge\|v\|/2$ by the triangle inequality.
Thus $I+G^{-1}BZ_0$ is injective, hence onto. For $y\in K$ solve
\[
 (I+G^{-1}BZ_0)v=G^{-1}y,\qquad
 \|v\|\le2\|G^{-1}y\|\le8R .
\]
Then $y=(G+BZ_0)v$. Adding and subtracting $BVGv$ and using
$MU^{-1}G=G+BVG$ from \eqref{eq:shear} gives
\[
 y=MU^{-1}GQ_2v+(G+BVG)(I-Q_2)v+B(Z_0-VG)v .
\]
The coefficient is short: since $E$ is isometric,
\[
 \begin{aligned}
 \|U^{-1}GQ_2v\|^2
 &\le2\|GQ_2v\|^2+2\|EPGQ_2v\|^2\\
 &\le12\|Q_2v\|^2\le12(8R)^2\le(32R)^2.
 \end{aligned}
\]
Meanwhile the other two terms belong to
\[
 H=\operatorname{ran}((G+BVG)(I-Q_2))+
       \operatorname{ran}(B(VG-Z_0)).
\]
This is a single space independent of $y$. Rank subadditivity and the
two spectral deletions give $\dim H\le A_2/4+4A_1\le40016R$.
Thus the whole transformed body is contained in $M(32R B_2^n)+H$.
Pulling back the cover and the cost under the inverse normalization
does not increase that dimension.
Lemma~\ref{lem:exception} gives a feasible distortion at most
\[
 \sqrt2\cdot32R\cdot203+2\cdot40016R\le100000R .
\]
Here even replacing $\sqrt2$ by $2$ gives $93024R$.
Together with the direct case this proves feasibility of $100000R$
for all sufficiently large $n$, uniformly over all real norms.

\clearpage
\setlength{\abovedisplayskip}{8pt}
\setlength{\belowdisplayskip}{8pt}
\running{The fixed-record test}
\partline{PART II \quad WHAT A GOOD BASIS WOULD HAVE TO ENCODE}
\topic{A Gaussian test on a fixed subspace}\label{sec:test}
Reset the notation. The $n$ by $2n$ matrix $\Gamma$ has independent
standard Gaussian entries, and now $K=\Gamma B_1^{2n}$. From a putative
basis of small distortion we will obtain a coefficient matrix $C$,
sparsify it to $C'$ and approximate it on a grid by $\wh$.
The record $(r,\wh,J)$ specifies an error allowance $r$, the grid
matrix and a set of generators. It will force small regularized trace
but large energy. Since its construction depends on $\Gamma$, we first
bound the probability of this combination for a \emph{fixed} record.
The exponent in \eqref{eq:tail} will outweigh the count in \eqref{eq:entropy}.

\begin{lemma}\label{lem:test}
Let $r\ge1$ be an integer and $\lambda>0$. Fix a $2n$ by $n$ matrix
$C$ and an orthogonal projection $P$ on $\R^{2n}$ with
$PC=C$ and $\tr P\le n+r$. Neither may depend on the draw.
For an $n$ by $2n$ matrix $X$ of independent standard Gaussian entries put
\[
 Y=XC,\qquad A=\lambda(YY^*+\lambda I)^{-1},\qquad
 u=\tr A,\qquad e=\tr(AXPX^*).
\]
Then
\begin{equation}\label{eq:tail}
 \Prob\{u\le16r,\ e>600r^2\}\le 8n^4\,2^{-2r^2}.
\end{equation}
\end{lemma}

For the singular values $\sigma_i(Y)$, the trace $u$ is the sum of
$\lambda/(\sigma_i(Y)^2+\lambda)$, so poorly covered directions carry
the most weight. The energy $e=\|A^{1/2}XP\|_\F^2$ measures the
projection of the data in this metric. The right projection lets us
keep the original product probability space.

\begin{proof}
Write $B=CC^*$, $V=AXP$ and $b=u^2+ru$. Thus $PB=BP=B$,
$\ip{X}{V}_\F=e$, and $0\prec A\preceq I$. The regularized
Gram matrix is positive definite for every $X$. Differentiating the
inverse identity in a direction $H$ gives
\[
 D_HA=-\lambda^{-1}A(HBX^*+XBH^*)A,\qquad
 D_HV=AHP+(D_HA)XP .
\]
The divergence is the trace of the derivative on the space of
rectangular matrices. On matrix units one checks that the traces of
$H\mapsto UHW$ and $H\mapsto UH^*W$ are $\tr U\,\tr W$ and
$\ip{U}{W}_\F$, respectively. In the transpose term the two factors
are $AXB$ and $AXP$; they need not be equal. Hence
\begin{equation}\label{eq:div}
 \begin{aligned}
 \diver V
 &=u\tr P-\lambda^{-1}u\tr(BX^*AXP)
             -\lambda^{-1}\tr(BX^*A^2XP)\\
 &=u\tr P-u(n-u)-\tr(A-A^2)\\
 &\le u^2+ru=b .
 \end{aligned}
\end{equation}
Cyclicity removes $P$ against $B$, and $AXBX^*=\lambda(I-A)$.
Thus the ambient dimension cancels.

\step{Derivatives along the field}
Substitute $H=V$ above. Since $VB=AXB$ and $A$ commutes with
$XBX^*$, we get
\[
 D_VA=-2A^2(I-A),\qquad D_Vu\ge-2u,\qquad
 D_Vb=(2u+r)D_Vu\ge-4b .
\]
Differentiating $e$ also differentiates both copies of $X$.
Using $P^2=P$ gives
\[
 \begin{aligned}
 D_Ve&=\tr\big((D_VA)XPX^*\big)+2\tr(A^2XPX^*)\\
     &=2\tr(A^3XPX^*)\le 2e .
 \end{aligned}
\]
These estimates use $0\preceq A^2(I-A)\preceq A$ and
$A^3\preceq A$ by spectral calculus. Since $XPX^*\succeq0$,
we also have $0\le e\le\|XP\|_\F^2\le\|X\|_\F^2$.

\clearpage
\step{Integration by parts}
For the standard normal density $\varphi$, $\varphi'(x)=-x\varphi(x)$.
If $f$ is $C^1$ and $f,f'$ have polynomial growth, $\varphi f$ and
its derivative are integrable, and $\varphi f$ vanishes at both ends.
Integrating its derivative gives $\E[\gamma f(\gamma)]=\E f'(\gamma)$.
Summing this identity over coordinates gives
$\E\ip{X}{F(X)}_\F=\E\diver F(X)$. Fubini applies under polynomial
growth since Gaussian variables have all absolute moments.
Here $A$ is smooth, $\|A\|\le1$, and the formula for $D_HA$ bounds
its coordinate derivatives by a constant times $1+\|X\|_\F$.
Thus $V,e,b$ and their first derivatives have polynomial growth,
also after weighting by the positive-part powers used below.

\step{A polynomial recurrence}
We control the positive excess above twice the divergence bound,
without assuming an exponential moment. Put $\psi=e-2b$, $z=\psi_+$,
and $I_p=\E[(e-b)z^p]$ for integers $p\ge1$. The integrand is
nonnegative: on $z>0$ one has $e>2b\ge0$.
For $p\ge2$, the function $s\mapsto(s_+)^p$ is continuously
differentiable even at zero, with derivative $p(s_+)^{p-1}$.
Apply integration by parts to $F=Vz^p$. By \eqref{eq:div},
\[
 \begin{aligned}
 \E[e z^p]&=\E[(\diver V)z^p+pz^{p-1}D_V\psi],\\
 I_p&\le p\,\E[(2e+8b)z^{p-1}]\le12p\,I_{p-1}.
 \end{aligned}
\]
Indeed $2e+8b\le12(e-b)$ when $e\ge2b$, and off that region the
weight vanishes. At $p=1$ no differentiation at the corner is used.
Indeed $0\le(e-b)z\le e^2\le\|X\|_\F^4$. For $N=2n^2$ entries,
expanding the square of their sum of squares gives
$\E\|X\|_\F^4=3N+N(N-1)=N(N+2)\le8n^4$ by independence and the
scalar fourth moment (integrate $x^3$ by parts).
Fix $p$ and use $12j\le12p$ at steps $2\le j\le p$.
Induction yields $I_p\le8n^4(12p)^p$.

On $z>24p$ we have $e-b\ge1$, hence the integrand is at least
$(24p)^p$. Markov's inequality gives
$\Prob(z>24p)\le8n^4\,2^{-p}$. Choose $p=2r^2$. If $u\le16r$ then
$2b\le544r^2$, so $e>600r^2$ forces $z>56r^2>48r^2=24p$.
This proves \eqref{eq:tail}.
\end{proof}

\running{Gaussian moments and scales}
\topic{From a basis to a distribution on generators}\label{sec:body}
Retain $L=\log n$ and set, for this part only,
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 B_0=2^{18},\qquad K_0=2^{22},\qquad a_0=2^{-16},\\
 t=a_0s(n),\qquad k=\ceil{K_0t\sqrt L},\qquad \lambda=k/t .
 \end{gathered}
\end{equation}
Writing $\kappa=n^{2/3}L^{1/3}$ for the real $k$ of Part I,
we have $64\kappa\le k<64\kappa+1$ and $\kappa s(n)^2=n^2$.
For the rest of Part II we work in sufficiently large dimensions,
so $L\ge1$ and
\[
 t\le n,\qquad k\ge16,\qquad 128k\le n,\qquad 38400kt^2<n^2 .
\]
Indeed $\kappa\to\infty$, $\kappa/n\to0$ and $t\le\kappa$. Moreover
$64a_0^2\le kt^2/n^2<(64+1/\kappa)a_0^2$.
The limit is $2^{-26}<1/38400$.

\step{Two tests for the sample}
Let $\delta=1/100000$ and $c_*=\delta/2$. Outside an exception of
probability at most $2\e^{-n}$,
\begin{equation}\label{eq:design}
 \|\Gamma\|^2\le400n,\qquad
 \frac1{2n}\sum_{j=1}^{2n}|\ip{v}{g_j}|\ge c_*\|v\|
 \quad(v\in\R^n).
\end{equation}
\clearpage
\running{The Gaussian body}
For $\eta>0$, a maximal family on
the unit sphere with pairwise distances $>\eta$ is an $\eta$-net of
cardinality at most $(1+2/\eta)^n$: compare disjoint closed balls of radius $\eta/2$
about its points with the ball of radius $1+\eta/2$. This bound
also makes the successive addition of separated points terminate.

For a fixed unit vector $v$, the entries of $\Gamma^*v$ have the
product standard Gaussian law: each linear form has variance one
by the characteristic function, and different columns involve
disjoint sets of entries. A scalar standard Gaussian $\gamma$ satisfies
\[
 \E\e^{\gamma^2/4}=\sqrt2,\qquad
 \E\e^{1-|\gamma|/\delta}\le\int_\R 3\e^{-|x|/\delta}\,\dd x
 =6\delta .
\]
The first equality follows by combining the exponent with the
Gaussian density, the second by bounding the density by one and
$\e$ by three. Independence and exponential Markov give
\[
 \begin{aligned}
 \Prob\{\|\Gamma^*v\|^2\ge100n\}
 &\le 2^n\e^{-25n}\le\e^{-5n},\\
 \Prob\Big\{\sum_j|\ip{v}{g_j}|\le2n\delta\Big\}
 &\le (6\delta)^{2n}.
 \end{aligned}
\]
Use the first bound on a $1/2$-net and the second on a
$\delta/40$-net. Each failure probability is at most $\e^{-n}$ since
$5\e^{-5}\le\e^{-1}$ and $(1+80/\delta)(6\delta)^2<\e^{-1}$.
The coarse net gives
$\|\Gamma^*\|\le10\sqrt n+\|\Gamma^*\|/2$, hence
$\|\Gamma\|=\|\Gamma^*\|\le20\sqrt n$. By Cauchy--Schwarz the
average in \eqref{eq:design} has Lipschitz constant at most
$\|\Gamma^*\|/\sqrt{2n}\le20$. Passing from the fine net to the
sphere loses at most $20\delta/40=\delta/2$. Extend by homogeneity.

\step{The obstruction to small distortion}
The support function of $K=\Gamma B_1^{2n}=\conv\{\pm g_j\}$ is
$p_\Gamma(x)=\|\Gamma^*x\|_\infty$. By \eqref{eq:design} the
evaluation map is injective, so this is a norm. Its unit ball consists
exactly of points satisfying $\ip{x}{\pm g_j}\le1$ for all signs and
indices, hence is $K^\circ$. Conversely, if $x^*y\le p_\Gamma(x)$
for every $x$, the functional $\Gamma^*x\mapsto x^*y$ on the range
has sup-norm dual bound one. Extend it by Hahn--Banach, writing the
extension as $z\mapsto z^*v$. Testing the signs of $v$ gives
$\|v\|_1\le1$; agreement on the range gives $y=\Gamma v$.

Suppose some feasible distortion is at most $c_*t$. Its matrix
in \eqref{eq:fit} gives an invertible $N$ with columns in $K$ and
$\|N^{-1}g_j\|_1\le c_*t$ for each $j$. Put
$w_i=\|N^{-*}e_i\|>0$. Averaging the last inequalities and applying
\eqref{eq:design} to each row of $N^{-1}$ gives
$c_*\sum_iw_i\le c_*t$. Write $Ne_i=\Gamma v_i$, $\|v_i\|_1\le1$.
Multiplying this column by $a_i>0$ gives squared coefficient cost
at most $a_i^2$ and squared inverse-row length $w_i^2/a_i^2$.
Balance them by setting $Ce_i=\sqrt{w_i}\,v_i$. Then
\begin{equation}\label{eq:small}
 \begin{gathered}
 Y=\Gamma C=N\diag(\sqrt{w_i})\ \text{is invertible},\qquad
 c_i=\|Ce_i\|_1,\\
 \sum_i c_i^2\le t,\qquad \|Y^{-1}\|_\F^2=\sum_iw_i\le t.
 \end{gathered}
\end{equation}
We will exclude \eqref{eq:small} without assuming an optimal basis.
The candidate $C$ may depend on the sample; it cannot be used
directly in Lemma~\ref{lem:test}.

\step{An enlarged frame}
Fix a candidate $C$ in \eqref{eq:small}. Since $Y$ is invertible,
$c_i>0$. Put $p_{ji}=|C_{ji}|/c_i$ and take $\xi_{ji}=1$ for
$C_{ji}\ge0$, $-1$ otherwise. Then $Ce_i=c_i\sum_jp_{ji}\xi_{ji}e_j$
with $p_{\cdot i}$ a probability vector. The ridge block below
stabilizes inversion; the generator block tracks the cost of sampling.
Weight the generators by
\begin{equation}\label{eq:weights}
 q_j=\sum_i c_i^2p_{ji},\qquad
 \Dg=\diag\left(\frac{kq_j}{B_0t^2}\right),\qquad
 \tr \Dg\le \frac{k}{B_0t}.
\end{equation}
Indeed $\sum_jq_j=\sum_i c_i^2\le t$. Define
\[
 V_0=[\,Y\ \ \sqrt\lambda I\ \ \Gamma \Dg^{1/2}\,],\quad
 M_0=(V_0V_0^*)^{-1},\quad W_0=V_0^*M_0,\quad
 d=\tr(M_0\Gamma \Dg\Gamma^*).
\]
\clearpage
These blocks have widths $n,n,2n$. Since $V_0V_0^*\succeq YY^*\succ0$,
$\tr M_0\le\tr((YY^*)^{-1})\le t$.
Also $V_0W_0=I$, $W_0^*W_0=M_0$, and $\Pi_0=W_0V_0$ is an
orthogonal projection of rank $n$. Its last block of diagonal
entries has sum $d$, so $0\le d\le n$. The middle block has sum
$\lambda\tr M_0\le k$. Hence the sum of the squared lengths of the
first $n$ rows of $R_0=I-\Pi_0$ is
$n-\tr(M_0YY^*)=\lambda\tr M_0+d\le k+d$, because $R_0^2=R_0=R_0^*$.
Finally the definition of $\Dg$ gives the exact identity
\begin{equation}\label{eq:energy}
 \sum_i c_i^2\sum_jp_{ji}\|W_0g_j\|^2
 =\sum_j q_j g_j^*M_0g_j=\frac{B_0t^2d}{k}.
\end{equation}
This is the link between the initial cost of sampling and the
geometric mass that survives in the last block.

\running{Deterministic rounding}
\topic{Rounding by shears that preserve one equation}\label{sec:round}
In this section $\Gamma$ and the candidate in \eqref{eq:small} are
fixed. We replace the first $n$ columns of $V_0$, one at a time,
keeping $\Dg$ and both other blocks fixed. At each stage $V$ is the
current frame, $W$ is a right inverse and $R=I-WV$. The letter $R$
now denotes a residual matrix. The only randomness used here is a
finite averaging device for one step. Fix
\[
 \eps=1/1024,\qquad \alpha=1/1023,\qquad (1+\alpha)\eps=\alpha .
\]

\step{A two-point law}
For an unprocessed column $i$, let $f_i$ be the corresponding
first-block unit vector of $\R^{4n}$; $e_i$ still indexes the $n$
coefficient columns. Put $p_j=p_{ji}$, $a_j=\xi_{ji}f_i^*Wg_j$ and
$\mu=\sum_jp_ja_j$. To make the shear increment square to zero, we
preserve one scalar exactly. Seek a random probability vector $\pi$
on at most two indices of $\supp p$ with $\E\pi=p$ and
\begin{equation}\label{eq:preserve}
 \sum_j\pi_j a_j=\mu \quad\text{for every outcome}.
\end{equation}
Split $p_j=l_j+h_j$ according as $a_j\le\mu$ or $a_j>\mu$:
$l_j=p_j\mathbf1_{\{a_j\le\mu\}}$, $h_j=p_j-l_j$.
The deficits $b_j=l_j(\mu-a_j)$ and excesses $h_j(a_j-\mu)=:b'_j$
have the same sum $s\ge0$ since $\sum_jp_j(a_j-\mu)=0$. If $s>0$
put $\beta_j=b_j/s$ and $\eta_j=b'_j/s$; otherwise put $\beta=\eta=p$.
For every ordered pair $(j,l)$ form the nonnegative vector
\[
 m_{jl}=l_j\eta_l e_j+h_l\beta_j e_l
\]
in the generator coordinates. The identity $b_j\eta_l=b'_l\beta_j$
holds also when $s=0$, since all deficits and excesses then vanish.
It gives $\ip{a}{m_{jl}}=\mu\|m_{jl}\|_1$.
The vectors sum to $p$ because both partner distributions have
total mass one. Discard zero vectors and choose
$\pi=m_{jl}/\|m_{jl}\|_1$ with probability $\|m_{jl}\|_1$.
This proves all the assertions, including support and the barycenter.

\step{One update}
With the current $W$ fixed, average $N_i$ independent copies of $\pi$, where
\[
 N_i=1+\ceil{\eps^{-1}c_i^2\sum_j p_{ji}\|Wg_j\|^2}.
\]
Denote the average by $\bar\pi$. The proposed column
$v_i'=c_i\sum_j\bar\pi_j\xi_{ji}e_j\in\R^{2n}$ has support of size at most
$2N_i$ and $\ell_1$ length at most $c_i$. Put
$v=\Gamma(v_i'-Ce_i)\in\R^n$ and $z=Wv\in\R^{4n}$. Then
\begin{equation}\label{eq:step}
 f_i^*z=0,\qquad \E z=0,\qquad \E\|z\|^2\le\eps .
\end{equation}
Indeed $f_i^*z=c_i\sum_j(\bar\pi_j-p_j)a_j=0$ by \eqref{eq:preserve},
and the barycenter gives centering. For one draw the squared length of
$\sum_j\pi_j\xi_{ji}Wg_j$ is at most $\sum_j\pi_j\|Wg_j\|^2$
by convexity. Subtracting the mean decreases the second moment.
For the average of the centered draws all off-diagonal terms vanish
by independence, so the bound for $z$ is
$c_i^2\sum_jp_{ji}\|Wg_j\|^2/N_i\le\eps$.

\clearpage
\running{A simultaneous rounding bound}
Since $VW=I$, we have $Vz=v$ and $Rz=0$. The increment
$zf_i^*$ squares to zero by \eqref{eq:step}. The update is therefore
\begin{equation}\label{eq:update}
 V'=V(I+zf_i^*),\qquad W'=(I-zf_i^*)W,\qquad
 R'=(I-zf_i^*)R .
\end{equation}
The new column $i$ is $\Gamma v_i'$, all others are unchanged, and $V'W'=I$.
Indeed $I-W'V'=(I-zf_i^*)R(I+zf_i^*)$ and $Rz=0$ removes the
right factor. The new inverse need not be least-norm.

\step{Charging each row once}
For pending indices $U$ and any $F$ with $4n$ rows put
\[
 H_U(F)=\|F\|_\F^2+\alpha\sum_{j\in U}\|f_j^*F\|^2,\qquad
 J_U(F)=\|F-R_0\|_\F^2+\alpha\sum_{j\in U}\|f_j^*F\|^2 .
\]
Use $J_U$ only for residuals. In $H_U$ treat a vector as a one-column
matrix. With $U'=U\setminus\{i\}$ and $F'=(I-zf_i^*)F$,
\[
 \E H_{U'}(F')\le H_U(F),\qquad \E J_{U'}(R')\le J_U(R).
\]
Indeed $-z(f_i^*F)$ has mean zero and expected squared norm at most
$\eps\|f_i^*F\|^2$, also after restriction to $U'$. The linear terms
average to zero even with the fixed reference $R_0$.
Removing row $i$ pays for the increase since
$(1+\alpha)\eps\|f_i^*F\|^2=\alpha\|f_i^*F\|^2$.

If $s$ draws have been spent, let
\[
 \begin{aligned}
 S_U(s,W)&=s+\sum_{i\in U}
   \left(2+\eps^{-1}c_i^2\sum_j p_{ji}H_U(Wg_j)\right),\\
 S_*&=2n+1026\,B_0t^2d/k .
 \end{aligned}
\]
The removed summand bounds $N_i$ since $1+\ceil{x}\le2+x$ and
$H_U$ dominates the squared length. Each remaining summand is
nonincreasing in expectation by the same calculation for $Wg_j$.
We track three quantities together: draws spent and budgeted, the
size of the right inverse, and displacement of the residual. The score
\begin{equation}\label{eq:score}
 \Phi_U(s,W,R)=
 \frac{S_U(s,W)}{S_*}+\frac{H_U(W)}{2t}
                   +\frac{J_U(R)}{\alpha(k+d)}
\end{equation}
satisfies
$\E\Phi_{U'}(s+N_i,W',R')\le\Phi_U(s,W,R)$.
All denominators are strictly positive.

Initially $s=0$, $U=\{1,\ldots,n\}$, $W=W_0$ and $R=R_0$.
Each term is at most one. For the first, use
$H_U(F)\le(1+\alpha)\|F\|_\F^2$,
$\eps^{-1}(1+\alpha)=1024^2/1023\le1026$ and \eqref{eq:energy}.
For the second use $(1+\alpha)\tr M_0\le2t$.
For the third use $J_U(R_0)\le\alpha(k+d)$ by the first-block row mass.
At each step choose a positive-weight outcome with score at most
its average. Induction applies since the pending columns are unchanged.
We need no probability measure on a tree of choices.

Finally $U=\varnothing$ and each nonnegative term is at most three.
Collect the chosen columns as $C'$. Write $\#\supp C'$ for the number of
nonzero entries. With $V_n=[\,\Gamma C'\ \ \sqrt\lambda I\ \ \Gamma \Dg^{1/2}\,]$,
$V_nW_n=I$ and $R_n=I-W_nV_n$, we have proved
\begin{equation}\label{eq:rounded}
 \begin{aligned}
 \#\supp C'&\le12n+6200\,B_0t^2d/k,&
 \sum_i\|C'e_i\|_1^2&\le t,\\
 \|W_n\|_\F^2&\le6t,&
 \|R_n-R_0\|_\F^2&\le 3(k+d)/1023 .
 \end{aligned}
\end{equation}
For the support bound, sum the column supports to get at most twice
the final draw count, hence at most $6S_*$; $6\cdot1026=6156\le6200$.
The column length bound follows at each replacement and implies
$\|C'\|_\F^2\le t$.

\clearpage
\setlength{\abovedisplayskip}{11pt}
\setlength{\belowdisplayskip}{11pt}
\running{Information after rounding}
\topic{The information that survives}\label{sec:survive}
Put $r=\ceil{k+d}$, $Y'=\Gamma C'$ and $M'=(V_nV_n^*)^{-1}$.
The ridge block $\sqrt\lambda I$ keeps the Gram matrix positive
definite. Since $0\le d\le n$, we have $k\le r\le k+n+1$.
We use the same squared-norm inequality three times:
\[
 \|A\|_\F^2\le \tfrac32\|B\|_\F^2+3\|B-A\|_\F^2 .
\]
The difference of the two sides, right minus left, is
$\tfrac12\|2A-3B\|_\F^2$.

\step{An approximate inverse}
Take the first $n$ rows of $W_n$ as a square matrix $T$.
The top left block of $R_n$ is $I-TY'$. The corresponding block of
$R_0$ has squared Frobenius norm at most $k+d$ by the row-mass bound.
Apply the preceding inequality to these blocks, in that order.
By \eqref{eq:rounded} the bound is $(3/2+9/1023)(k+d)\le4r$.
Restricting $W_n$ to its first rows does not increase its Frobenius norm, so
\begin{equation}\label{eq:trial}
 \|T\|_\F^2\le6t,\qquad \|I-TY'\|_\F^2\le4r .
\end{equation}

\step{A surviving block of the row projection}
Let $\Pi=V_n^*M'V_n$. Both $\Pi_0$ and $\Pi$ are orthogonal
projections of rank $n$, whereas $W_nV_n$ need not be orthogonal.
Since $V_n(I-\Pi)=0$,
$(R_n-R_0)(I-\Pi)=(\Pi_0-W_nV_n)(I-\Pi)=\Pi_0(I-\Pi)$.
Expanding traces using idempotence gives
\[
 \|\Pi-\Pi_0\|_\F^2=2n-2\tr(\Pi_0\Pi),\qquad
 \|\Pi_0(I-\Pi)\|_\F^2=n-\tr(\Pi_0\Pi).
\]
Since right multiplication by $I-\Pi$ is contractive,
\begin{equation}\label{eq:proj}
 \|\Pi-\Pi_0\|_\F^2=2\|\Pi_0(I-\Pi)\|_\F^2
 \le2\|R_n-R_0\|_\F^2\le\frac{6(k+d)}{1023}.
\end{equation}
For an orthogonal projection, the squared norm of a column equals
its diagonal entry. If $d\ge k$, the right side of \eqref{eq:proj}
is at most $12d/1023<d/64$. Let $d'$ be the squared Frobenius norm
of the last $2n$ columns of $\Pi$; for $\Pi_0$ this quantity is $d$.
Comparing the old block with the new one gives
$d\le(3/2)d'+3d/64$. Thus
\[
 d'=\sum_j (\Dg)_{jj}\,g_j^*M'g_j\ge d/2\quad(d\ge k).
\]
Each summand is a diagonal entry of $\Pi$ and is at most one.

If $r\ge4k$, then $r<k+d+1$ and $k\ge1$ give $d\ge r/2\ge k$.
Thus $d'\ge r/4$. On the set $S=\{j:g_j^*M'g_j<B_0rt/(8k)\}$,
\[
 \sum_{j\in S}(\Dg)_{jj}g_j^*M'g_j
 \le\frac{B_0rt}{8k}\tr\Dg\le r/8
\]
by \eqref{eq:weights}. The complement contributes at least $r/8$.
Each term is at most one, so there are at least $\ceil{r/8}$ eligible
indices. Select a subset $J$ of these indices with
\begin{equation}\label{eq:select}
 |J|=\floor{r/8},\qquad
 g_j^*M'g_j\ge B_0rt/(8k)\quad(j\in J).
\end{equation}
For $r<4k$ put $J=\varnothing$. In both cases $|J|\le r$.

\clearpage
\running{Trace and energy on the grid}
\step{A finite grid}
The chosen columns still depend on real-valued coefficients. To get
a finite family we must approximate $C'$ without losing either
the small residual in \eqref{eq:trial} or the energy in \eqref{eq:select}.
The two requirements impose different bounds on the same error.

Replace each entry $x$ of $C'$ by
$\sgn(x)\floor{n^4|x|}/n^4$, obtaining $\wh$.
This is rounding toward zero, so neither support nor magnitude can
increase. Set $\wy=\Gamma\wh$ and $\Delta=\wy-Y'$. Then
\[
 \|\wh\|_\F^2\le t,\qquad
 \|\wh-C'\|_\F^2\le 2n^{-6},\qquad
 \|\Delta\|_\F^2\le800n^{-5}.
\]
Each of $2n^2$ errors has size at most $n^{-4}$. Applying
\eqref{eq:design} columnwise multiplies their sum of squares by at
most $400n$. Since $t\le n$ and $k\ge16$, eventually
\[
 6t\|\Delta\|_\F^2\le4800n^{-4}\le1,\qquad
 2\|\Delta\|_\F^2\le1600n^{-5}\le16/n\le\lambda .
\]
The first bound gives $\|T\Delta\|_\F^2\le\|T\|_\F^2\|\Delta\|_\F^2\le1$.
The squared-norm inequality at the start of Section~\ref{sec:survive}
and \eqref{eq:trial} now yield
\[
 \|I-T\wy\|_\F^2\le\tfrac32\|I-TY'\|_\F^2+3\|T\Delta\|_\F^2
 \le 6r+3\le 9r .
\]

\step{The trace test}
Let $H=\wy\wy^*+\lambda I$, $A=\lambda H^{-1}$, $u=\tr A$.
For $Z_*=\wy^*H^{-1}$ we have $Z_*H=\wy^*$. The objective
$F(Z)=\|I-Z\wy\|_\F^2+\lambda\|Z\|_\F^2$ expands as
$n-2\tr(Z\wy)+\tr(ZHZ^*)$. Write $E=Z-Z_*$. The normal equation
gives $\tr(EHZ_*^*)=\tr(E\wy)$, so the linear terms cancel:
\[
 \begin{aligned}
 F(Z)&=F(Z_*)+\|E\wy\|_\F^2+\lambda\|E\|_\F^2,\\
 F(Z_*)&=n-\tr(H^{-1}\wy\wy^*)=\lambda\tr(H^{-1})=u .
 \end{aligned}
\]
No inverse of $\wy$ is needed. Testing at $T$ gives
\begin{equation}\label{eq:ridge}
 u=\min_Z F(Z)\le9r+6\lambda t=9r+6k\le15r .
\end{equation}

\step{The energy test}
The elementary inequality $(U+V)(U+V)^*\preceq2UU^*+2VV^*$
follows by expanding $(U-V)(U-V)^*\succeq0$. Apply it to
$\wy=Y'+\Delta$. The second grid bound gives
$2\Delta\Delta^*\preceq2\|\Delta\|_\F^2 I\preceq\lambda I$. Hence
\[
 H\preceq2Y'Y'^*+2\lambda I\preceq2(M')^{-1}.
\]
Indeed $(M')^{-1}=Y'Y'^*+\lambda I+\Gamma\Dg\Gamma^*$ and
$\Gamma\Dg\Gamma^*\succeq0$. Both matrices are positive definite;
inverting gives $A\succeq(\lambda/2)M'$. If $r\ge4k$, each selected
column contributes at least $(\lambda/2)B_0rt/(8k)=B_0r/16$ by
\eqref{eq:select}. Also $\floor{r/8}\ge r/16$ since $r\ge16$. Thus
\begin{equation}\label{eq:large}
 \sum_{j\in J}g_j^*Ag_j\ge B_0r^2/256\qquad(r\ge4k).
\end{equation}

\clearpage
\running{Testing every description}
\topic{Testing every description}\label{sec:records}
The record is $(r,\wh,J)$, where $\wh\in\R^{2n\times n}$ and
$J\subseteq\{1,\ldots,2n\}$. It does not contain $V_n,W_n,T,\Dg$ or
the rounding choices. Those objects were used only to
force inequalities on the record. We first show what the record
would imply, and then bound the number of records.

\step{Fix the record before the draw}
For each integer $k\le r\le k+n+1$ and pair $(\wh,J)$ with $|J|\le r$ and
$\|\wh\|_\F^2\le t$, fix an orthogonal projection $P$ whose range
contains the columns of $\wh$ and the coordinate vectors $e_j$ for
$j\in J$, with $\tr P\le n+|J|$. To construct one, start with zero.
For each required vector $v$ form $w=(I-P)v$. If $w\ne0$ add
$ww^*/\|w\|^2$ to $P$, otherwise make no change. Since $Pw=0$,
the new projection fixes the old range and $v$; its trace increases
by at most one. Thus $P\wh=\wh$ even if $\wh$ is rank deficient.
Fix the same projection for a given pair regardless of $r$.

In Lemma~\ref{lem:test} use $X=\Gamma$, $C=\wh$ and this $P$.
With $A,u$ as in Section~\ref{sec:survive}, put
$e=\tr(A\Gamma P\Gamma^*)$. The functions $e,u$ are continuous
in the entries for a fixed record, since $\lambda>0$. Except on
the measurable test failure $\{u\le16r,\ e>600r^2\}$, of probability
at most $8n^4\,2^{-2r^2}$, we have
\begin{equation}\label{eq:pass}
 u\le16r\quad\Longrightarrow\quad e\le600r^2 .
\end{equation}
We show that a record arising from \eqref{eq:small} on a sample
satisfying \eqref{eq:design} must fail this test. Inequality
\eqref{eq:ridge} already gives $u\le15r$.

\step{Large records}
If $r\ge4k$, expand the trace using $P^2=P$:
\[
 e=\sum_{j=1}^{2n}(\Gamma Pe_j)^*A(\Gamma Pe_j)
 \ge\sum_{j\in J}g_j^*Ag_j
 \ge (B_0/256)r^2=1024r^2>600r^2 .
\]
All terms are nonnegative, $Pe_j=e_j$ for $j\in J$, and the last
bound is \eqref{eq:large}.

\step{Small records}
If $r<4k$, then $u\le16r\le64k\le n/2$.
Put $V=A\Gamma P$ and $Q=V^*\wy$. Since $P\wh=\wh$,
\[
 \ip{Q}{\wh}_\F=\tr(\wy^*A\wy)=\lambda(n-u).
\]
The identity $\wy\wy^*V=\lambda(\Gamma P-V)$ gives
\[
 \|Q\|_\F^2=\tr(V^*\wy\wy^*V)
 =\lambda(e-\|V\|_\F^2)\le\lambda e,
\]
where $\ip{V}{\Gamma P}_\F=e$ follows from $P^2=P$. Thus
$\lambda^2(n-u)^2\le\lambda e\,t$ by Cauchy--Schwarz and
$\|\wh\|_\F^2\le t$. If \eqref{eq:pass} held, we would have
\[
 n^2\le 4e\,t/\lambda\le2400r^2t^2/k
 \le38400kt^2<n^2
\]
by $r<4k$ and the parameter choice. Hence again $e>600r^2$.
Neither case divides by the norm of any recorded column.

\clearpage
\running{Counting the records}
\step{Deterministic enumeration}
For each integer $k\le r\le k+n+1$ use a list of length
\[
 m_r=\ceil{12n+6200\,B_0t^2r/k}.
\]
A slot is either blank or a position and a signed integer between
$-n^5$ and $n^5$. Divide its value by $n^4$ and sum contributions
at each position. Use $2n$ additional bits to encode $J$. Discard
decoded records violating $\|\wh\|_\F^2\le t$ or $|J|\le r$.
This fixed list covers all needed records: \eqref{eq:rounded} and
$d\le r$ bound the number of nonzero entries, and each grid integer
has magnitude at most $n^4\sqrt t\le n^5$. Assign a distinct slot
to each nonzero entry and pad the rest. In particular a single grid
approximation is available for every allowed choice of $J$.

There are $1+2n^2(2n^5+1)\le8n^7\le n^{10}$ slot symbols for
$n\ge2$. Let $N_r$ be the number
of distinct records after filtering. The all-blank list and empty
set give a record, and repetitions in decoding can only lower the
count. Write $U_r$ for the unfiltered code bound. Then
\[
 1\le N_r\le U_r:=2^{2n}(n^{10})^{m_r}.
\]
Taking logarithms before filtering and allowing for the ceiling gives
\begin{equation}\label{eq:entropy}
 \log N_r\le\log U_r\le(130n+62000\,B_0t^2r/k)L\le r^2/2 .
\end{equation}
Indeed $2n\log 2+10(12n+1)L\le(122n+10)L\le130nL$ for $n\ge2$.
Since $\kappa^3=n^2L$, $\kappa\le n$ and $k\ge64\kappa$,
we have $k^2\ge4096\,nL$. Divide by $r^2$, use $r\ge k$ and
$k^2\ge K_0^2t^2L$, and bound the two terms respectively by
$130/4096<1/4$ and $62000\,B_0/K_0^2=62000/2^{26}<1/4$.

\step{Failure probability and direction of inclusion}
For the $n+2$ admissible values of $r$, the union of all failing
record tests has probability at most
\[
 \sum_{r=k}^{k+n+1} U_r\,8n^4\,2^{-2r^2}
 \le 8n^4(n+2)\exp\big(-(2\log 2-1/2)k^2\big)\le\e^{-n}
\]
in the large dimensions under consideration. Indeed $L\ge1$,
$2\log 2-1/2\ge1/2$, $k^2\ge4096n$, and $\log x\le x-1$ gives
$\log 8+4\log n+\log(n+2)+n\le 6n+4\le k^2/2$.

The order of the quantifiers matters. For each sample where
\eqref{eq:design} holds, existence of \emph{any} candidate
\eqref{eq:small} implies membership in this union. Indeed the
rounding construction produces a covered record, and the two cases
above force its failure. We never condition on that record being
selected, or require a measurable selection of a candidate basis.

Let $\mathcal G_n$ be the complement of the union of the net
exceptions in \eqref{eq:design} and the failing record tests.
This is a measurable event since all the tests are finite in
number and involve continuous functions. For large $n$,
\[
 \Prob(\mathcal G_n^c)\le3\e^{-n},
 \qquad \Gamma\in\mathcal G_n
 \ \Longrightarrow\
 \begin{cases}
 p_\Gamma \text{ is a norm},\\
 D\ge c_*a_0s(n)\ \text{for every feasible }D .
 \end{cases}
\]
Indeed a smaller feasible $D$ would give \eqref{eq:small} since
$t=a_0s(n)$. This proves the large-dimensional Gaussian bound.

\clearpage
\running{Closing the quantifiers}
\subsection*{\color{ink}All dimensions and the radius}
Choose a fixed integer $n_0\ge2$ beyond all the preceding thresholds.
They are uniform in the body and the sample. Put $C_2=\max(3,\e^{n_0})$.
For $2\le n<n_0$ take the empty Gaussian good set: $C_2\e^{-n}\ge1$
makes the probability inequality valid. This does not furnish a
deterministic lower witness.

\step{A feasible upper map in every dimension}
For an arbitrary norm $p$, its unit ball is compact since the
minimum of $p$ on the sup-norm sphere is positive. Maximize the
absolute determinant of $n$ columns from that ball. Small multiples
of the coordinate vectors give a positive competitor, so the
maximizer $B$ is a basis. Replacing column $i$ by any point $x$ of
the ball multiplies its determinant by $(B^{-1}x)_i$. Consequently
$\|B^{-1}x\|_\infty\le p(x)$ by homogeneity, and
$p(x)\le\|B^{-1}x\|_1\le n\|B^{-1}x\|_\infty$ by the column bounds.
Thus $n$ is feasible. Since feasibility is preserved when the bound
increases, $C_1=100000+\sum_{2\le j<n_0}j/s(j)$ works as the upper
constant in every dimension $n\ge2$. Indeed for $2\le n<n_0$ the
sum contains $n/s(n)$, and for $n\ge n_0$ Part I applies.

\step{An actual lower witness}
Choose $n_1\ge n_0$ so $C_2\e^{-n}<1$ for every $n\ge n_1$.
In each such dimension the good set is nonempty.
Take the norm of any good sample.
For $2\le n<n_1$ take the sup norm itself, of distance one by the
identity and the lower bound one on all distortions. Replacing
$c_*a_0$ by
\[
 c_1=\min\left\{c_*a_0,\ \left(1+\sum_{2\le j<n_1}s(j)\right)^{-1}\right\}>0
\]
gives a witness in every dimension: $c_1s(n)\le1$ for $2\le n<n_1$.

\step{Order of the infimum and supremum}
Write $\mathcal D(p)$ for the set of feasible $D$ in \eqref{eq:fit}.
The upper map makes this set nonempty for every norm $p$; it is
bounded below by one. For the chosen witness $p_n$ the lower bound
holds for \emph{every} feasible $D$. Consequently
\[
 \begin{aligned}
 &\mathcal D(p)\ne\varnothing,\qquad
 1\le\inf\mathcal D(p)\le C_1s(n) \quad\text{for every norm }p,\\
 &c_1s(n)\le\inf\mathcal D(p_n)
 \le\sup_p\inf\mathcal D(p)\le C_1s(n).
 \end{aligned}
\]
Thus the set of infima is nonempty and bounded above. By the
coordinate identification at the outset its supremum is $\rad(n)$.
Neither an extremal space nor an extremal isomorphism has been
assumed to exist.

Finally the Gaussian decay rate is $b=1$. The constants
\[
 c=\min\{c_1,c_*a_0,b\},\qquad C=\max\{C_1,C_2\}
\]
are positive and fixed before choosing $n$. Decreasing the lower
constant and increasing the prefactor preserve the estimates, since
$C_2\e^{-bn}\le C\e^{-cn}$. This proves both assertions.\hfill$\square$

\par\medskip
\noindent\textbf{Formalisation.} A Lean 4 proof of the theorem is available at\\
\href{https://github.com/BroadbentJim/lean-cube-radius}{\texttt{github.com/BroadbentJim/lean-cube-radius}}.

\begingroup
\small
\setlength{\parskip}{0pt}

\endgroup

\begin{thebibliography}{9}
\raggedright
\bibitem{FNY}
O. Friedland, A. Naor and P. Youssef.
\emph{On the Banach--Mazur radius of $\ell_\infty^n$}.
\href{https://arxiv.org/abs/2608.21112v2}{arXiv:2608.21112v2}, 2026.
\bibitem{F}
O. Friedland.
\emph{Variational sparsification, functional Helly theorems, and
distance to the cube}.
\href{https://arxiv.org/abs/2610.36917v2}{arXiv:2610.36917v2}, 2026.
\end{thebibliography}
\end{document}